\documentclass[11pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=25mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{array,amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,titlesec,fancyhdr}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{HTML}{142F43}
\definecolor{teal}{HTML}{00665E}
\definecolor{muted}{HTML}{53697A}

\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={Sharp bounds for rectangular permanents with prescribed slice sums},
 pdfsubject={Extremal combinatorics and discrete optimization}}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{0.7em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{teal}}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .5ex}{1.3ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .4ex}{1ex}
\newtheoremstyle{prop}{8pt}{8pt}{\itshape}{}{\sffamily\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{prop}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prp}[lem]{Proposition}
\newtheorem{thm}[lem]{Theorem}
\newtheorem{cor}[lem]{Corollary}

\DeclareMathOperator{\per}{per}

\newcommand{\caseof}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\file}[1]{\texttt{\small #1}}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\inj}{\per_{\mathrm{inj}}}
\newcommand{\OPT}{\mathcal{M}}
\begin{document}
\thispagestyle{opening}
\noindent{\sffamily\bfseries\small\color{teal}EXTREMAL COMBINATORICS\quad / \quad RESEARCH NOTE
\hfill 23 DECEMBER 2026}\par
\vspace{3pt}
\noindent{\color{teal}\rule{\linewidth}{1.3pt}}\par\vspace{9pt}
\noindent{\sffamily\bfseries\fontsize{22}{25}\selectfont\color{ink}
Sharp bounds for rectangular permanents\\
with prescribed slice sums\par}
\medskip
\noindent\textbf{Abstract.}
We determine the maximum injection permanent of a rectangular array with entries in $[0,1]$ and prescribed first-index slice sums in $[1,2]$. The maximum depends on the other dimensions only through the total number of spare labels. An extremal array can be built from pairs of rows that exchange labels and groups of rows that share a spare label. We prove the formula for a more general problem of choosing disjoint sets of prescribed sizes. The proof separates cycles from paths ending at unused labels. For one spare label we compute the optimum in $O(n\log n)$ comparisons and arithmetic operations. With a variable number of spare labels, deciding whether the maximum is at least $2$ is strongly NP-complete, even for matrices.

\section{The extremal problem}
Fix integers $n\ge2$, $d\ge1$, and $t_1,\ldots,t_d\ge0$. Put
$t=\sum_{j=1}^d t_j$ and $[u]=\{1,\ldots,u\}$. Consider arrays $A$ of shape
$n\times(n+t_1)\times\cdots\times(n+t_d)$ with entries in $[0,1]$.
The sum over the slice with first index $i$ is $1+r_i$, where $0\le r_i\le1$.
We impose no other margins. Define
\[
 \inj A=\sum_{\substack{\sigma_j:[n]\hookrightarrow[n+t_j]\\1\le j\le d}}
             \prod_{i=1}^n A_{i,\sigma_1(i),\ldots,\sigma_d(i)} .
\]
Each term chooses one entry per row and uses distinct labels in each
other coordinate. For $d=1$ this is the ordinary rectangular permanent.

Take a matching $P$ on $[n]$. For $t>0$, partition the unmatched rows into
$t$ labeled sets $B_1,\ldots,B_t$, allowing empty sets. Call these sets
\emph{stars}. For $t=0$ leave the unmatched rows as singletons of weight one.
Set
\begin{equation}\label{eq:main}
 \OPT_t(r)=\max_{P,B_1,\ldots,B_t}
 \prod_{\{i,j\}\in P}(1+r_i r_j)
 \prod_{\ell=1}^t\Bigl(1+\sum_{i\in B_\ell}r_i\Bigr).
\end{equation}

\begin{thm}\label{thm:main}
The largest possible value of $\inj A$ is $\OPT_t(r)$. An optimum exists
with at most two nonzero entries in each first-index slice.
\end{thm}

For example, a $6\times7$ matrix with every row sum equal to two has
maximum permanent $12$. Two pairs each contribute two choices and
the last two rows share column seven, giving three choices.
Section~\ref{sec:sorted} derives this optimum and gives explicit values for
all dimensions when every slice sum is two.

\caseof{Scope}
The data constrain only sums over the first-index slices. Requiring
additional margins can exclude the constructions. For instance, with two rows,
three columns and both row sums equal to two, a star attains three.
Imposing column sums $4/3$ instead excludes that star. Indeed,
the permanent equals $4-\sum_j A_{1j}A_{2j}$. Those column sums force
each product to be at least $1/3$, with equality only at endpoints
$1$ and $1/3$. No row of three such endpoints sums to two.

\clearpage
\section{Disjoint sets and the upper bound}\label{sec:proof}
Let $k_i\ge1$ be integers and $|W|=\sum_i k_i+t$. For each row $i$ give
each $k_i$-subset $S$ of $W$ a weight $w_i(S)\in[0,1]$, with
$\sum_S w_i(S)=1+r_i$. Sum $\prod_i w_i(S_i)$ over all tuples of pairwise
disjoint sets. Denote this sum by $Z$. A restricted menu simply fixes
some weights at zero.

\begin{lem}[A weighted path bound]\label{lem:path}
In a tree oriented towards a root, mark a set $B$ of edges. For each
$i\in B$, give absence and presence the weights $1,r_i$ in either order.
For each path to the root, record its intersection with $B$, allowing
the empty path. The sum of the product weights of the distinct records
is at most $1+\sum_{i\in B}r_i$.
\end{lem}
\begin{proof}
Both sides are affine in each $r_i$ separately. It suffices to check
$r_i\in\{0,1\}$, by successive linear interpolation. Edges of ratio zero
have a forced state in every positive record. Among the $h$ edges
of ratio one, a nonempty intersection is determined by its edge
farthest from the root, since the rest of the path from there is unique.
This gives at most $h+1$ records of positive weight, each of weight one.
\end{proof}

\begin{prp}\label{prp:upper}
Every feasible system of weights satisfies $Z\le\OPT_t(r)$.
\end{prp}
\begin{proof}
Holding all other rows fixed makes the objective linear in one row.
Move unit weight to its best option and $r_i$ to the next best, in
order of the coefficients. Repeat for all rows. If $r_i=0$, a second
option can be given zero weight. We may enlarge the menus first. Each
row has at least two possible sets since $n\ge2$.

Assume the resulting sum is positive. Choose one successful tuple as
reference, calling its sets $A_i$ and the alternatives $D_i$. Match
$A_i\setminus D_i$ bijectively to $D_i\setminus A_i$ by directed arcs
marked $i$. Every vertex has outdegree at most one, since the $A_i$ are
disjoint. A change of row $i$ selects all arcs marked $i$.

For a successful tuple, the new occupancy at each vertex equals its
reference occupancy plus selected indegree minus selected outdegree.
It lies in $\{0,1\}$. Thus a selected arc entering an occupied vertex
forces its outgoing arc, and at most one selected arc can enter any
vertex. The selected arcs form disjoint cycles and paths ending at
the $t$ unused vertices. For each unused vertex the arcs leading to
it in the full graph form a tree, and at most one selected path ends there.

In the full graph, selecting one arc on a directed cycle forces
the next, and hence the whole cycle. Merge cycles sharing a mark,
transitively. Each resulting group of marks
$C$ has one common change bit and at least two marks, since a row's
removed and added sets are disjoint. Its two pattern weights $u,v$ satisfy
$0\le u,v\le1$ and $uv=\prod_{i\in C}r_i$. Hence
$u+v\le1+uv\le1+r_i r_j$ for any two distinct $i,j\in C$.

For every remaining row that can change, retain just one of its arcs.
It lies in a tree, since some successful choice selects that arc and
it is on no cycle. The cycle bits and the path records on the retained
arcs determine every row choice. Even when a cycle mark occurs in a
tree, its weight is counted only in its cycle group. Likewise, a row
with arcs in several trees is charged only where its retained arc lies. Summing over all
combinations of records can only increase $Z$. Apply Lemma~\ref{lem:path}
to each tree. Fixed rows have weight at most one. Keep the chosen pair
in each cycle group and assign all omitted rows to a star if $t>0$,
or leave them unmatched otherwise. This gives~\eqref{eq:main}.
\end{proof}

\clearpage
\section{Attainment and the role of the dimensions}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Tag every coordinate label with its axis, so that
$W=\{(j,x):1\le j\le d,\ 1\le x\le n+t_j\}$ has size $nd+t$.
Identify the entry at $(i,x_1,\ldots,x_d)$ with row $i$'s weight on
$\{(1,x_1),\ldots,(d,x_d)\}$. Give every other $d$-set weight zero.
Two chosen tuples are compatible precisely when their tagged sets
are disjoint. Proposition~\ref{prp:upper} therefore gives the upper bound.

For the reverse inequality, take an optimal partition in~\eqref{eq:main}.
In row $i$ put weight one at $(i,\ldots,i)$ in the last $d$ coordinates.
Put weight $r_i$ at an alternative tuple constructed as follows, leaving
all other entries zero.

\caseof{Pairs}
For $\{i,j\}\in P$, let rows $i,j$ exchange labels $i,j$ on the first
of these $d$ axes. Either both rows change or neither does. This
contributes $1+r_i r_j$.

\caseof{Stars}
Assign each star a distinct spare label $(j,x)$ with $x>n$. In each
of its rows change only coordinate $j$ to $x$. At most one row in
that star can change, so its factor is $1+\sum_{i\in B_\ell}r_i$.
Different stars use different spare labels, even when they use the
same axis. No change takes a label from another block.

\caseof{No spares}
For $t=0$ we can pair all but at most one row, since adding a pair
never decreases the objective. An odd leftover row changes its first
coordinate to a label of some pair. That pair must use both of its
labels in any valid selection. Thus the leftover row contributes one.
Multiplication gives equality for every distribution of the $t$ labels.
\end{proof}

\begin{cor}[Independent choices with caps]\label{cor:cover}
On $|W|=\sum_i k_i+t$, row $i$ independently draws a $k_i$-set.
The probability of any particular set is at most $m_i\in[1/2,1]$.
Over all such laws, the largest probability of pairwise disjointness is
\[
 \left(\prod_i m_i\right)\OPT_t(r),\qquad r_i=(1-m_i)/m_i.
\]
For $t=0$, disjointness is equivalent to an exact cover.
\end{cor}
\begin{proof}
Divide each row's probabilities by $m_i$ and apply
Proposition~\ref{prp:upper}. To attain equality reserve $k_i-1$ private
elements for row $i$, leaving $n+t$ common elements. Use the attaining
matrix construction above for the last element of each set and
multiply the weights in row $i$ by $m_i$.
\end{proof}

\caseof{Example}
With ratios $(1,1,1/2,1/2)$ and one spare, a pair on the first two
rows and a star on the last two give $2(1+1/2+1/2)=4$. The associated
caps are $(1/2,1/2,2/3,2/3)$, so the probability is $4/9$.
The next section shows that this is optimal for any positive set sizes.
For singleton sets the matrix of weights before normalization is
\[
 \begin{pmatrix}
 1&1&0&0&0\\
 1&1&0&0&0\\
 0&0&1&0&1/2\\
 0&0&0&1&1/2
 \end{pmatrix}.
\]
The top two rows choose one of two bijections on columns one and two.
In the bottom two rows, column five can be unused or assigned to
exactly one of the two rows.

\clearpage
\section{Sorting the pairs}\label{sec:sorted}
Relabel so $r_1\ge\cdots\ge r_n$. Write
$L_h=\prod_{j=1}^h(1+r_{2j-1}r_{2j})$ and $L_0=1$.
\begin{lem}\label{lem:prefix}
Some optimizer in~\eqref{eq:main} pairs the first $2h$ rows consecutively
and assigns the remaining rows to stars when $t>0$.
For $t=0$ the optimum is $L_{\lfloor n/2\rfloor}$.
\end{lem}
\begin{proof}
For $t>0$ minimize the number of pairs among optimizers. For any
pair with ratios $a,b$ and star of factor $S$, merging the pair into
the star would replace $S(1+ab)$ by $S+a+b$. Thus $Sab>a+b$, so
both ratios are positive. If this star contains $c>a$, exchanging $a,c$
changes these two factors' product by
\[
 (c-a)((S-c)b-1)>0,\qquad
 (S-c)b>1+b(1/a-c)\ge1.
\]
This contradicts optimality. Thus the paired rows form a prefix up to ties.
For $t=0$ we may leave only a smallest ratio unmatched if $n$ is odd.

Within the paired rows let $a,b$ be the two largest ratios. If they
have different partners $x,y$, the gain from pairing $a,b$ together is
$(1+ab)(1+xy)-(1+ax)(1+by)=(a-y)(b-x)\ge0$.
Continue on the remaining rows.
\end{proof}

\begin{cor}[One spare]\label{cor:one}
The maximum is computable with $O(n\log n)$ comparisons and arithmetic
operations. More precisely,
\begin{equation}\label{eq:one}
 \OPT_1(r)=\max_{0\le h\le\lfloor n/2\rfloor}
 F_h,\qquad F_h=L_h\left(1+\sum_{i>2h}r_i\right).
\end{equation}
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:prefix} and maintain the prefix product and remaining
sum in one scan after sorting. In fact $F_h>F_{h-1}$ holds precisely
when $a=r_{2h-1}$ and $b=r_{2h}$ are positive and
$1+\sum_{i>2h}r_i>1/a+1/b$. The left side decreases weakly and
the right side increases weakly. No increase is possible once a zero
is reached. Hence one can stop at the first nonincrease.
\end{proof}

\caseof{All slice sums equal to two}
For $r_i=1$ and $t\ge1$, set $m=n-2h$, $u=\lfloor m/t\rfloor$ and
$v=m-tu$ for each candidate $h$. Balancing the star sizes gives
\[
 \OPT_t(\mathbf{1})=\max_{0\le h\le\lfloor n/2\rfloor}
        2^h(1+u)^{t-v}(2+u)^v .
\]
Indeed, moving a row from a star of size $x$ to one of size $y\le x-2$
increases their product by $x-y-1$. In particular the following maxima
hold for six rows.
\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Shape & $h=0$ & $h=1$ & $h=2$ & $h=3$ & Maximum\\ \midrule
$6\times7$ & 7 & 10 & 12 & 8 & \textbf{12}\\
$6\times8$, $6\times8\times6$ or $6\times7\times7$ &16&18&16&8&\textbf{18}\\
\bottomrule
\end{tabular*}
\end{center}
For $n\ge2t$, divide each candidate by $2^{n/2}$. Each star of size
$b$ now contributes $(1+b)2^{-b/2}$. Its maximum is $3/2$ at $b=2$,
and among odd sizes its maximum is $\sqrt2$ at $b=1,3$, by comparing
successive terms two places apart. Thus for even $n$ we may use $t$ stars of size
two. For odd $n$ at least one star must be odd, and taking one of
size one and the others of size two is optimal. Pair all remaining rows.

\clearpage
\section{Deciding whether a given value is attainable}\label{sec:hard}
The input specifies the row data for an $n\times(n+t)$ matrix, $t\ge1$, with
$r_i=b_i/D$ given by nonnegative integers $b_i\le D$ and one positive
common denominator $D$. The question concerns the maximum over all
matrices with these data. Given a rational threshold, membership in NP
follows from~\eqref{eq:main}. A certificate lists the pairs and the star
label of each remaining row. Empty stars contribute one, so even for
binary $t$ we multiply at most $n$ rational factors of polynomial bit length.

\begin{thm}\label{thm:hard}
When $t$ is part of the input, deciding whether $\OPT_t(r)\ge2$ is
strongly NP-complete, even when $n=3t$.
\end{thm}
\begin{proof}
Start from \textsc{3-Partition}~\cite{gj} with $t\ge2$, $3t$ positive
integers $B/4<a_i<B/2$ and $\sum_i a_i=tB$. Put $Q=16t^3B^2$.
Choose the least nonnegative integer $q$ with $(Q+q)^t\ge2Q^t$ and set
\[
 s=q/Q,\qquad r_i=s a_i/B,\qquad D=QB.
\]
Since $(1+1/(2t))^t<e^{1/2}<2\le(1+1/t)^t$ and $Q/t$ is integral,
$1/(2t)<s\le1/t$. The derivative of $(1+x)^t$ is less than $3t$ on
$[0,1/t]$, so rounding upwards gives
\begin{equation}\label{eq:gap}
 0\le(1+s)^t-2<3t/Q<1/(4t^2B^2).
\end{equation}
Since $\sum_i r_i=ts$, the lightest star has factor $S\le1+s\le2$. For any pair $a,b$ of
ratios we have $Sab<a+b$ since $0<a,b<1$. Merging it into that star
strictly improves the product. Thus every optimizer uses only stars.

Let $x_j$ be the sum of the original integers in star $j$. The product
is $\prod_j(1+s x_j/B)$ with $\sum_j x_j=tB$. If all $x_j=B$, it reaches
$(1+s)^t\ge2$, and each star necessarily has three rows. Otherwise,
bound the product over all unbalanced integer load vectors. Moving one
unit from a larger load to a smaller load differing by at least two
strictly increases it. Repeating this step decreases the sum of squared loads until all equal $B$. Immediately before equality the loads are
$B-1,B+1$ and $t-2$ copies of $B$. Consequently the product is at most
\[
 (1+s)^t-(1+s)^{t-2}s^2/B^2<2
\]
by~\eqref{eq:gap} and $s>1/(2t)$. The balancing argument bounds the product even if the
intermediate loads cannot be realized by whole items. Binary search
finds $q$ using integer powers in polynomial time, and $D$ is polynomial
in $t,B$. This proves strong hardness with a fixed threshold.
\end{proof}

\caseof{Fixed $t\ge2$}
Take a \textsc{Partition} instance~\cite{gj} of at least two positive
integer weights. Normalize them to sum to one and append $t-2$ ratios of $1/2$. The lightest star has factor at
most $3/2$, so the same merging argument excludes pairs. The product
reaches $(3/2)^t$ exactly when all star loads are $1/2$. Each appended
item fills a star, leaving an equal split of the original items. Conversely,
for fixed $t$ a pseudo-polynomial algorithm tries each prefix of
Lemma~\ref{lem:prefix} and tracks attainable integer loads of the first
$t-1$ stars as each remaining $b_i$ is assigned. The last load follows
from their total. There are at most $(nD+1)^{t-1}$ states per step.
The final states give all possible star products, which are multiplied
by $L_h$ before maximizing.

\clearpage
\section{Related results and finite checks}
\caseof{Matrix bounds}
Row extremization has a classical precedent in Hwang~\cite{hwang}.
For square matrices, after reduction to two entries per row, a positive
diagonal allows a block triangular decomposition. Each nontrivial
fully indecomposable diagonal block contains both entries of its rows.
The bound of Hwang, Kr\"auter and Michael~\cite[Eq.~(3)]{hkm} then gives
$1+\prod_{i\in C}r_i$ on such a block $C$. This also leads to the
$t=0$ matrix formula by the pairing argument. For multidimensional
diagonal permanents, see Taranenko~\cite{tar}.

Sra's sharp rectangular inequality~\cite[Thm.~5.1]{sra} uses row norms.
For a $6\times7$ matrix with two unit entries in each row, the norm
of each row is $\sqrt{2}$ by~\cite[Eq.~(1.4)]{sra}. The resulting bound
is $8(7!)^{1/7}\approx27.04$. Under the entry cap and prescribed sums,
the maximum is $12$ by~\eqref{eq:one}. The constraints differ in the two problems.

\caseof{Allocation}
With the pairs fixed, the star product is the $t$th power of smoothed
Nash social welfare for identical additive values and unit initial
utilities~\cite{ks}. The partition reductions in Section~\ref{sec:hard}
use this familiar balancing principle. The permanent problem requires
also ruling out pairs and, for threshold two, controlling rounding.
The common denominator in the algorithm matters for separately encoded
rational inputs~\cite{woj}.

\caseof{Reproducibility}
Run the scripts in \file{anc/} with Python 3.8 or later, without
optimization. On the grid $\{0,1/4,1/2,3/4,1\}$,
\file{rect\_checks.py} compares 1,824 matching and prefix optima and
1,320 array optima obtained by enumerating two-position layouts up to
symmetry. The latter use $2\le n\le4$, $1\le d\le3$ and $t\le2$.
\file{check\_rectangular.py} also checks sets of size two.
\file{threshold\_checks.py} tests all 323 admissible input multisets
for $t=2,3$ and $3\le B\le24$. These checks supplement the proofs.

\smallskip\noindent{\small\color{muted}This note develops Sections 5--6 of the
\href{https://github.com/ckw1140/pancake/tree/main/cover-extrema}{repository draft
\emph{Weighted exact covers and Latin transversals}}. The proofs here are self-contained.}


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{hwang} S.-G. Hwang.
\href{https://doi.org/10.1016/0024-3795(90)90055-H}{Maximum permanents on certain classes of nonnegative matrices}.
\emph{Linear Algebra Appl.} 132 (1990), 103--113.
\bibitem{hkm} S.-G. Hwang, A. R. Kr\"auter and T. S. Michael.
\href{https://doi.org/10.1016/S0024-3795(98)10040-X}{An upper bound for the permanent of a nonnegative matrix}.
\emph{Linear Algebra Appl.} 281 (1998), 259--263.
\bibitem{tar} A. A. Taranenko.
\href{https://arxiv.org/abs/1412.1933}{Upper bounds on the permanent of multidimensional $(0,1)$-matrices}.
arXiv:1412.1933 (2014).
\bibitem{sra} S. Sra. \href{https://hexagonmath.org/2610.00731v1}{A sharp Br\'egman--Minc bound for permanents}.
Hexagon 2610.00731v1 (2026).
\bibitem{ks} N. Kell and K. Sun.
\href{https://doi.org/10.1609/aaai.v37i5.25708}{Approximations for indivisible concave allocations with applications to Nash welfare maximization}.
\emph{Proc. AAAI} 37 (2023), 5705--5713.
\bibitem{gj} M. R. Garey and D. S. Johnson.
\emph{Computers and Intractability}. W. H. Freeman, 1979.
Problems SP12 and SP15.
\bibitem{woj} D. Wojtczak.
\href{https://arxiv.org/abs/1802.09465}{On strong NP-completeness of rational problems}.
arXiv:1802.09465 (2018), Theorem 5.
\end{thebibliography}
\endgroup
\end{document}